\documentclass[11pt]{article}
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}
\newtheorem{cor}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\delta}
\title{Bounded centers exclude unique twelve-face optima near equal segment lengths}
\author{Atsuo Sadahiro}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For five parallel segments in three dimensions, a unique optimal detecting family of twelve signed triangles can occur at positive margin for arbitrarily small length differences. We prove that along any such sequence with all half-lengths tending to one, the maximum distance of a center from the origin tends to infinity. We first exclude a quadrilateral projection left open by an earlier dimension argument. We then exclude the remaining normalized axes in the earlier rim classification using a quadratic sign constraint, a projected triangle inequality and a metric comparison sensitive to the order of the rim labels. For a prescribed relative spread $t$, the infimum of the normalized radius over all such configurations is asymptotic to $C t^{-\alpha}$ for some $C>0$ and rational $\alpha>0$. The argument does not compute these constants.
\end{abstract}
\section{Statement}
For a unit vector $u$ and positive half-lengths $h_i$, consider the five segments $C_i=c_i+[-h_i,h_i]u$ in $\R^3$. Their margin is
\[
 M=\max\left\{0,\min_{\|v\|=1}\max_{1\le i\le5}
 \bigl(|v\cdot c_i|-h_i|v\cdot u|\bigr)\right\}.
\]
Reflecting a segment through the origin gives $C_{-i}=-C_i$. We use the certificate formulation of \cite[Theorem 1]{P3}. A face selects three different absolute labels with signs, identifying simultaneous sign reversal. Its weight is the distance from zero to the convex hull of the three selected segments. A set of faces detects if each signed edge (also modulo reversal) occurs an even number of times and the number of faces with alternating signs in increasing absolute-label order is odd. Its value is the smallest weight in the set. The greatest detecting value equals $M$. A face of weight at least $M$ qualifies. Uniqueness always refers to the entire maximizing set of faces among all detecting sets, including competitors of different cardinalities.

\paragraph{The question.}
For prescribed positive lengths and unrestricted centers, a unique optimum of size twelve exists exactly when no four lengths coincide \cite[Theorem 19]{P3}. That theorem uses full lengths, whereas here $h_i$ denotes a half-length. The change of units preserves multiplicities. For example, take $h_i=1+(i-1)t/4$ for $t>0$. Every such list admits a realization. Can the centers stay in a fixed ball about zero as $t$ tends to zero? This is the boundedness question posed in \cite[Introduction and Sections 23--27]{P3}.

\begin{thm}
For every finite $R>0$ there exists $\epsilon(R)>0$ such that if $\max_i\|c_i\|\le R$, $\max_i|h_i-1|<\epsilon(R)$ and $M>0$, the optimal detecting family cannot be unique and have size twelve.
\end{thm}
Equivalently, any sequence of unique size-twelve optima with positive margins and $h_i\to1$ must have $\max_i\|c_i\|\to\infty$. A bounded subsequence contradicts the stated exclusion, and its failure for a fixed $R$ produces such a subsequence by taking tolerances $1/n$. Section 12 gives a scale-invariant consequence for the infimum over configurations. Neither assertion addresses shortest optimal size in the presence of ties.

\paragraph{Inputs and contributions.}
Project the signed centers along the axis. Appendix C excludes a quadrilateral before we invoke the hexagonal analysis of \cite[Theorems 20--22 and their proofs]{P3}. Thus in the generic reduction the projected hull is a hexagon. Its three opposite vertex pairs give the rim labels. The linear map $T$ sends the three chosen signed rim centers in space to the standard basis. We first narrow the possible limits of $Tu$.
\begin{thm}
Under the boundedness, convergence, positivity and uniqueness assumptions above (bounded centers, $h_i\to1$, $M>0$, unique twelve-face optimum at each stage), every subsequential normalized axis limit in the generic rim reduction is, up to signed permutation,
\[
 (a,a,0),\qquad 0<a<1/2.
\]
\end{thm}
Theorem 1 of \cite{P4} excludes the endpoint $(1/2,1/2,0)$ only. Sections 2--5 below exclude three nonzero limiting coordinates. Sections 6--11 then exclude the open interval left by Theorem 2. In particular the interior of the mixed edge in Section 7 requires a separate argument, and the two orders of the first coordinates in Section 10 have different metric limits. Some proofs and notation extend \cite[Sections 3--8]{P4}. We state where the estimates change. The proof of the power law in Section 12 uses the exclusion and standard real algebraic geometry, independently of the disk enumeration once Theorem 1 is granted.
\section{Geometric and finite inputs}
\paragraph{General position.}
Keep all half-lengths fixed. A displacement of each center by at most $e$ moves any convex combination of signed segment points by at most $e$, using the same coefficients and segment parameters. Reversing the displacement proves a two-sided bound $e$ on each weight change. The same bound holds for the value $b(Y)$ of every detecting family $Y$ and for the maximum $M$.
 
At stage $n$ write $S_n$ for the unique optimizer and
\[
 \Gamma_n=M_n-\max_{Y\ne S_n} b(Y)>0
\]
where $Y$ ranges over other detecting supports. A displacement smaller than the stagewise bound $\min(1/n,M_n/2,\Gamma_n/3)$ keeps the margin positive and the optimizer unique, with a remaining gap greater than $\Gamma_n/3$. No uniform lower bound on $\Gamma_n$ is needed. In fact for maximum displacement $e$ the gap against each competitor is at least $\Gamma_n-2e$. The unique support is therefore preserved, even if the set of individual faces at threshold changes.

\paragraph{Fixed lengths and admissible perturbations.}
Rotate the common axis to the vertical before perturbing the centers. We impose the conditions of \cite[Section 18]{P3}: distinct projected signed centers, no three collinear in projection, full dimension and no four lifted points of distinct absolute labels coplanar. We also impose independence of every three centers of distinct indices. These are simultaneous open dense conditions even with prescribed half-lengths. For example, scale the five centers $(i,i^2,i^3)$, $1\le i\le5$, by a common variable. For signed projected triples, distinct absolute labels give a nonzero area polynomial in the center variables, and an antipodal pair requires only that the third projection be off its line. The supplied determinant checks give nonzero leading terms on the displayed scaling for all 45 pairs, 120 projected triples, 80 signed quadruples of distinct indices and 10 unsigned bases. In the lifted determinants the fixed height shifts affect only lower powers. Thus none of these polynomials vanishes identically, and a finite union of their zero sets cannot fill any perturbation ball. The test centers only witness nonvanishing.

After these moves we pass to subsequences fixing the support, rim labels and oriented disk. The boundedness and half-length hypotheses persist. We start with the upper disk construction of \cite[Section 18]{P3}. No second perturbation or transfer through the inverse of a degenerating basis is required. At every stage the binary boundary kernel on qualifying faces has dimension one: an independent cycle would detect either directly or after addition of the optimizer, in either case contradicting uniqueness. In particular, the upper disk detects by \cite[Section 18]{P3}, and after reduction modulo reversal it must give the optimizer. When the rim has six vertices and both extra pairs are interior, Euler's formula gives $6+2\cdot4-2=12$ actual triangles. No cancellation is then possible.

For clarity, relabelling preserves evaluation on cycles. On the 40 reversal classes of signed triangles let $C$ be the binary boundary matrix with 20 edge rows. For each of the $2^5 5!$ signed permutations the change of the alternating indicator belongs to the row space of $C$, as checked in \texttt{scale.py}. It therefore vanishes on $\ker C$. The boundary condition itself is preserved by permutations of rows and columns.

\paragraph{Reduction from the classification.}

There is a gap in the dimension argument in \cite[Section 23]{P3}. With two rim pairs and two doubled interior labels, a fifth, singly represented label can still supply the missing dimension. Appendix C rules this case out using uniqueness. More precisely, write $2k$ for the rim size and $b$ for the number of doubled interior labels. We have $k\ge2$ by full planar dimension, $b\ge2$ by the disk count in Appendix C.1, and $k+b\le5$. Proposition 1 therefore leaves only $k=3,b=2$. Appendix C.6 verifies the basis change. The quadrilateral exclusion uses the margin identity and the upper disk but no later rim classification. Only from that point do we use the hexagonal part of the classification.

By the subsequent argument of \cite[Sections 23--25]{P3} the limiting axis, in decreasing order after signing, is $(a+b,a,b)$ with $0<a+b\le1/2$, $a\ge b\ge0$. We use \cite[Theorem 1]{P4} only on these hexagonal subsequences to exclude $b=0$, $a=1/2$. Assume $b>0$. We will also allow an exchange of 2 and 3, writing the limit as $d^*=(A_2+A_3,A_2,A_3)$, $A_2,A_3>0$. Put
\[ p_i=Tc_i,\quad p_{-i}=-p_i,\quad d=Tu,\quad G=MT,\quad
 \eta=\max_i h_i-\min_i h_i.
\]
A rotation $O$ of the input replaces $T$ by $TO^{-1}$, leaving $p_i$ and $d$ unchanged. Thus varying common axes can be made constant as required by \cite[Theorem 20]{P3}. The upper faces of the lifted points $p_i-h_{|i|}d$ in direction $d$ project to the triangulated disk described above. In the terminology of \cite[Sections 23--24]{P3}, its actual triangles retain the signs seen in this disk. Its rim order is $1,-2,3,-1,2,-3$ up to reversal, and both signs of 4 and 5 are interior. The strict triangle inequalities for the finite rim imply
\[
 c=d_3>0,\qquad d_1,d_2>0,\qquad |d_1-d_2|<c .
\]

Write $g=e_1-d^*$. By \cite[Sections 23--25]{P3}, $G\to gw^T$ for a unit $w$, $p_4\to e_1$ after signing and ordering extras, and the limit of $p_5$ is a signed vertex or an open mixed edge point of the coordinate octahedron. The translated lifted hull with vertices $p_i+(1-h_{|i|})d$ tends to this octahedron.
\paragraph{Scores and the four-label obstruction.}
For a vector $V$ write $z=d\cdot V$ and set
\[
 S_i(V)=V\cdot p_i-h_{|i|}z,\qquad B(V)=\|G^TV\|.
\]
For $V\ne0$ and $z\ge0$, the minimum scalar product on segment $i$ in unit direction $T^TV/\|T^TV\|$ equals $S_i(V)/\|T^TV\|$. Thus $\max_i S_i(V)\ge B(V)$, and all labels of an actual upper triangle attain this maximum at its outward normal. Four labels of different absolute values cannot simultaneously reach $B$: every triple among them would qualify in the same direction, producing the tetrahedral boundary as a cycle of even alternating parity. Adding it modulo two to the optimizer violates uniqueness. For $z<0$ the linear forms $S_i$ are used only in algebraic identities.

\section{Restrictions on the actual disk}
A carrier is the set of signed basis vertices of the smallest octahedral face containing a limiting point. Every actual triangle has cofacial carriers by convergence of supporting normals. A triangle with $-1$ in their union can only have limiting normal proportional to $R=(-1,1,1)$: with maximum absolute coordinate one, its first entry is $-1$ and the upper condition forces both other entries to be one. In particular neither $-2$ nor $-3$ can occur with $-1$.

Suppose such a triangle lacks coordinate $l=2$ or $3$ in its carrier union. Every rim label in the carrier of an extra in the triangle must itself occur in the triangle. Indeed, at unit upper normals $N$ with $z=N\cdot d>0$ the missing label has deficit $o(z)$ from the maximum by \cite[Section 25]{P3}: in the projected rim combination its coefficient tends to a positive number, and the weighted deficit is at most $2\eta z$. The limiting gradient of $B$ is $-g$, since $R\cdot g=-1$. In direction $-e_l$ the four score differences from $B$ therefore have limiting derivative $2A_l>0$ (the comparison point is $d^*-g$). A step of twice the deficit divided by $A_l$ stays upper and brings all four to threshold, impossible. Here the opposite rim sign is absent by cofaciality.

\paragraph{Open edges.}
By \cite[Section 24]{P3} such an edge must meet $Q=\operatorname{conv}\{\pm e_1,\pm(e_1-2d^*)\}$. The edge $2\bar3$ and its opposite miss $Q$ since $|x_2|+|x_3|\le 2(A_2+A_3)$, with equality at one possible only at the two nonbasis generators, whose last two entries have the same sign. Thus we may take the carrier $\{1,-2\}$. The upper test excluding simultaneous $-1,-2$ and the overlap test of \cite[Section 27]{P3} still apply. These tests depend only on the carriers and mixed rim. The independent enumeration in Appendix A for edge $1\bar2$ gives just one lift, containing $(2,-4,-5)$. Its carrier union lacks 3 and it omits $-1$, contradicting the preceding paragraph.

\paragraph{Vertices.}
Sign label 5 to tend to $e_j$. Enumerate as in the appendix of \cite{P4}, replacing its axis-dependent filters by those just proved. Reject opposite carriers, $-1$ with either $-2$ or $-3$, and missing rim labels as above. Full triangles cannot repeat a limiting facet by the interior-ray argument of \cite[Section 27]{P3}. Choose a pending rim or once-used interior edge and complete it recursively, forbidding repeated faces modulo reversal and excess edge counts. A disk is connected across edges, so this visits every disk. At twelve triangles require the six rim edges once, other used edges twice, interior degrees at least three, odd alternating count and binary boundary rank eleven modulo reversal (a second cycle contradicts uniqueness). The accompanying script gives
\[
\begin{array}{c|rrr}
j&1&2&3\\\hline
\text{allowed triples}&33&37&37\\
\text{candidate lifts}&0&8&8
\end{array}
\]
Exchange coordinates and labels 2 and 3 when $j=2$. This preserves the mixed rim and makes $j=3$.

\section{Horizontal interpolation}
We give the details adapted from \cite[Section 3]{P4} to track dependence on the limiting coordinates.
Assume $p_5\to e_3$. Write $E=d_1-d_2$ and $\delta=c-E>0$.
Define the one-parameter family of normals and its threshold by
\[
 N(k)=(-1,1-(\dd+c(k-1))/d_2,k),\quad
 B(N)=\|G^TN\|,\qquad H(k)=1-B(N(k))^2 .
\]
Here $N(k)\cdot d=0$. The score of $-1$ is one for every $k$. Define
\[
 K=\|G^T(0,-c/d_2,1)^T\|^2,\qquad
 L(k)=N(k)\cdot p_5,\quad m=L'(k)\to1,\quad p=(1-L(1))/m .
\]
Thus $K>0$, $K\to0$ and $H$ has quadratic coefficient $-K$. In the projected triangle $(-1,2,3)$ write
\[
 -p_4=-\alpha e_1+\beta e_2+\gamma e_3+\tau d,\qquad
 \alpha+\beta+\gamma=1 .
\]
All three coefficients are positive, as justified below, and $\beta,\gamma\to0$.

\paragraph{Common discrete information.}
All sixteen lifts after the exchange contain the actual triangles
\[
 (-1,2,-4),\quad(-1,3,-4),\quad(2,3,-4),\quad (1,-2,3).
\]

The first three are exactly the star of the interior vertex $-4$. Its projected location gives the asserted convex combination. The opposite vertex $4$ is also upper. Comparing the lifted vertex with the same projected combination gives $\tau\ge -\eta$. Reflecting the signed centers and using the opposite upper vertex gives $\tau\le\eta$. Passing to the limit gives $\alpha\to1$. The missing triple $(-1,2,3)$ cannot qualify. Otherwise toggling the four triangles of $(-1,2,3,-4)$ would give a detecting family of size ten at the margin. 

Each disk also contains $(1,-3,-5)$ and an actual triangle containing both 1 and 4.

\subsection{Pinning the horizontal threshold}
\paragraph{The missing triple.}
Normalize the direction tying $-1,2,3$ to have first coordinate $-1$. The solution is
\[
 N_0=(-1,1+(h_2-h_1)z_0,1+(h_3-h_1)z_0),\quad
 z_0=\frac{\dd}{1-d_2(h_2-h_1)-c(h_3-h_1)}\sim\dd .
\]
A common signed score at least $B$ would qualify the missing triple. Hence
$B(N_0)>1-h_1 z_0=1-\dd+o(\dd)$.

\paragraph{The neighboring actual triangle.}
An upper normal $N_*$ for $(2,3,-4)$ approaches the direction $(-1,1,1)$ since its limiting triangle spans that octahedral facet. Set its first coordinate to $-1$ and write $z_*=N_*\cdot d$. The nonnegative deficit
$\Delta=S_{-4}(N_*)-S_{-1}(N_*)$ satisfies
\[
 \alpha\Delta\le 2(\max h_i-\min h_i)z_* .
\]
Indeed subtract the weighted rim scores from the maximum and use the representation of $-p_4$ and the bound on $\tau$. Thus $\Delta=o(z_*)$. The last two coordinates of $N_*$ are $1+(h_i-h_1)z_*+\Delta$ for $i=2,3$. Taking the product with $d$ yields $z_*\sim\dd$. Therefore $B(N_*)\le1-h_1z_*+\Delta=1-\dd+o(\dd)$. Both normals are within $o(\dd)$ of $R=(-1,1,1)$, and $B$ is uniformly Lipschitz. This proves
\[
 B(R)=1-\dd+o(\dd).
\]

Along the short segment from $R$ to $N(1)$ the derivative of $B$ in coordinate 2 tends uniformly to $A_2$, by the rank-one limit and the nonzero limiting value of $B$. The displacement is $-\dd/d_2$, so $B(N(1))=1-2\dd+o(\dd)$. Hence $H(1)=(4+o(1))\delta$.
\paragraph{A chord of the projected hexagon.}
Put
\[
 b_0=\beta/d_2,\qquad J=\gamma-b_0c .
\]
The projected rim order is $1,-2,3,-1,2,-3$ up to reversal by the mixed-edge rule of \cite[Section 24]{P3}. The actual triangle $(1,-2,3)$ cuts off the corner $-2$. The projected interior vertex $4$ lies strictly on the other side of the chord joining 1 and 3, by the disk property and general position. The functional
\[
 U=(1,-(d_1+c)/d_2,1)
\]
annihilates $d$ and has value one at 1 and 3, and value greater than one at $-2$ by $d_1+c>d_2$. Thus
\[
 1>U\cdot p_4=1-b_0\dd-2J,\qquad J>-b_0\dd/2 .
\]

If $p\le0$, at $k=1$ both labels 3 and 5 score at least one. Also $-1$ scores one and $-4$ scores $1-\beta\dd/d_2$. All four exceed $1-2\dd+o(\dd)$ eventually, a contradiction. Thus $p>0$, with $p\to0$.

At the other end let $q=\max(0,(1+L(-1))/m)\to0$ and $b=-1-q$. Labels $-3,-5$ score at least one. Label 2 scores $1+(c+E+cq)/d_2>1$, and label $-1$ scores one. Thus $H(b)<0$.

At $a=1+p$, labels $-1,3,5$ score at least one. Label $-4$ scores $1-b_0\delta+Jp\ge1-b_0\delta(1+p/2)$. Four-label exclusion gives $H(a)\le 2b_0\delta(1+p/2)=o(\delta)$ as a one-sided bound.
Exact interpolation of the quadratic gives
\[
 H(1)=\frac{1-b}{a-b}H(a)+\frac{a-1}{a-b}H(b)+Kp(2+q).
\]

Using $H(b)<0$ gives
\[
 (4+o(1))\dd\le o(\dd)+Kp(2+q),\qquad
 \dd\le(1/2+o(1))Kp .
\]
In particular $\dd=o(K)$. Interpolation at $-1$ gives the other upper bound
\[
 H(-1)=\frac{qH(a)+(2+p)H(b)}{2+p+q}+Kq(2+p)
 \le o(K).
\]
No lower estimate at $-1$ is needed.

\subsection{Comparing the two competing scores}
For a normal $V=(r,s,k)$ set $z=d\cdot V$. Continue the upper score formulas as linear forms even when discussing the plane $z=0$. Write
\[
 W=S_1-S_{-3}=r+k+(h_3-h_1)z,\qquad
 A=h_1-h_4-\tau-b_0+J(h_3-h_1).
\]
From $r+s=(z+\dd r-c(r+k))/d_2$ we obtain the exact identity
\[
 S_4-S_1=Az-b_0\dd r-JW. \tag{1}
\]

\paragraph{Upper bound for $A$.}
Use an upper normal for $(1,-3,-5)$, scaled so $r=1$. This is possible because $S_1\ge B>0$ and $z>0$. Its equality $W=0$ determines the line
\[
 V(z)=(1,(z-d_1-ck(z))/d_2,k(z)),\qquad k(z)=-1+(h_1-h_3)z .
\]
At zero this is $-N(1)$, and $S_{-5}-S_1=L(1)-1=-mp$. Along the line the derivative of this difference equals
\[
 -V'(z)\cdot p_5+h_1-h_5\longrightarrow0
\]
because $V'(z)\to(0,1/A_2,0)$ and $p_5\to e_3$. At the actual normal the difference vanishes, so its parameter $z_5>0$ satisfies $p/z_5\to0$. Label 4 cannot exceed label 1 there. Equation (1) gives
\[
 A\le b_0\dd/z_5=o(K).
\]
More explicitly,
\[
 \frac{A_+}{K}\le b_0\,\frac{\delta}{Kp}\,\frac{p}{z_5}\longrightarrow0 ,
 \qquad A_+=\max(A,0).
\]
The middle factor stays bounded, with no lower bound on $z_5$ needed.

\paragraph{Lower bound for $A$.}
At a positive upper tie of 1 and 4 we have $r>0$ and $0\le W\le 2r+2(h_3-h_1)z$ by comparison with both signs of 3. Consequently
\[
 Az=b_0\dd r+JW\ge b_0\dd(r-W/2)
 \ge-b_0\dd(h_3-h_1)z .
\]
It follows that $A=o(K)$ and $\max(0,-J)=o(K)$. 
\section{The limiting quadratic}
For each fixed $V=(r,s,k)$ with $z^*=d^*\cdot V>0$, the score identity now gives
\[
 S_4\le S_1+o(K)\quad (k>-r),\qquad
 S_4\ge S_1-o(K)\quad (k<-r).
\]
Define the homogeneous quadratic $F(V)=(r-h_1z)^2-B(V)^2$. Let $\rho$ be the Euclidean norm of its six coefficients in the monomial basis. At $V=(0,-c/d_2,1)$ its value is $-K$. These vectors are bounded, hence $\rho>0$ and $K=O(\rho)$. Pass to a common subsequence with $F/\rho\to P$ in coefficients, $\|P\|_{\rm coeff}=1$, and $K/\rho\to\kappa\ge0$. Coefficient convergence is uniform on every bounded set of arguments. Any $o(K)$ error is $o(\rho)$, even for $\kappa=0$. We use only the indicated side of each score estimate.

Put $L=g\cdot V=r-z^*$. Where $r>|s|$, $|k|<r$ and $z^*>0$, we have $L>0$ because $2(A_2+A_3)\le1$. Only 1 and 4 can reach threshold eventually. Thus $S_1\ge B-o(K)$, giving $P\ge0$. For $k<-r$, $r>|s|$ and $z^*>0$, $L$ is again positive and $-3,-5$ strictly exceed threshold eventually. If $P>0$, factoring $F$ gives $S_1-B$ bounded below by a positive multiple of $\rho$, so 4 also qualifies along with 1, a contradiction. Hence $P\le0$ there. At $k=-r$ we have $z^*=A_2(r+s)>0$ for $r>|s|$. Continuity forces vanishing on an open part of that plane, so $P=(r+k)D$ for a linear form $D$.

\paragraph{Two exact directions in the finite-stage kernel.}
Write $S_1(V)=r-h_1d\cdot V$ and put
\[
 U_n=(0,-c/d_2,1),\qquad
 T'_n=(1,(1/h_1-d_1+c)/d_2,-1).
\]
Both vectors annihilate $S_1$ at the finite stage. They converge to $U,T'$ since $d_2\to A_2>0$. With $R_0(V)=r+k$, we have $R_0(U)=1$, $R_0(T')=0$, and $L(U)=L(T')=0$. Thus $P(U)=-\kappa$ and $P(T')=0$, the latter by the plane factor. In particular
\[
 \|G^TT'_n\|^2/\rho\to0,\qquad
 \frac{|\langle G^TU_n,G^TT'_n\rangle|}{\rho}
 \le\sqrt{\frac K\rho}\sqrt{\frac{\|G^TT'_n\|^2}{\rho}}\to0 .
\]
Evaluating $F/\rho$ at $U_n+tT'_n$ gives $P(U+tT')=-\kappa$ for every fixed real $t$. Since $P=R_0D$, this says $D(U)=-\kappa$ and $D(T')=0$. The two vectors span $\ker L$ by their first coordinates. Hence
\[
 P=R_0(\lambda L-\kappa R_0)
\]
for some real $\lambda$. This step does not divide by $K/\rho$.

\paragraph{Closing the two scale regimes.}
At the moving point $-N(-1)$ we have $r=k=1$, $z=0$, and $F=H(-1)$. Its limit has $L=1$. The one-sided bound $H(-1)\le o(K)$ implies
\[
 a_0=\lambda-2\kappa\le0 .
\]
At $(1,1,1)$ continuity from $r>|s|$, $|k|<r$, $z^*>0$ gives
\[
 b_0'=(1-2\sigma)\lambda-2\kappa\ge0,\qquad \sigma=A_2+A_3.
\]
Because $0<\sigma\le1/2$, we obtain
\[
 0\le b_0'-(1-2\sigma)a_0=-4\sigma\kappa\le0.
\]
This forces $\kappa=0$. To close this degenerate case, take $r=1,s=0,k\downarrow-1$ from above. Here $z^*\to A_2>0$ and $L\to1-A_2>0$, so $P\ge0$ gives $\lambda\ge0$. But $a_0\le0$ now gives $\lambda\le0$. This contradicts unit coefficient norm, including when $2\sigma=1$. Theorem 2 follows.\hfill$\square$

\section{An axis with one zero coordinate}
Now let $d^*=(q,q,0)$, $0<q<1/2$. Retain the notation of Section 2, including $p_4\to e_1$ and $g=e_1-d^*$, by \cite[Sections 24--25]{P3}. The only open edges possible for label 5 are $1\bar2$ and $1\bar3$ up to sign, by the contact argument of P3. An actual triangle cannot have both $-1,-2$ in its carrier union. When $-1$ occurs without $+2$, the limiting normal normalized in maximum norm is $(-1,1,k)$ with $|k|\le1$. In the missing-rim argument of Section 3, direction $-e_2$ then gives derivative $2q$. Likewise $-2$ without $+1$ gives $(1,-1,k)$, gradient $g$ for $B$, and derivative one in direction $-e_1$. For edge $1\bar3$ the surviving lift of Appendix A has $(3,-4,-5)$, so adding $-1$ gives a contradiction by the first test.

For edge $1\bar2$ write $p_5\to(1-t)e_1-te_2$, $0<t<1$. We repeat the enumeration of Section 3 with the new upper and missing-rim tests. For the edge, split each incident facet at the edge point by joining it to the opposite vertex, marking both pieces for a full rim triangle and just the corresponding piece for a nondegenerate subtriangle. Forbid double occupancy as in \cite[Section 27]{P3}. A triangle with the edge point, one endpoint and the third axis occupies the piece at that endpoint. The results from \texttt{boundary.py} are
\[
\begin{array}{c|rrrr}
\text{carrier of 5}&1\bar2&1&2&3\\\hline
\text{allowed triples}&37&39&44&43\\
\text{candidate lifts}&1&8&12&8
\end{array}
\]
The vertex lists agree exactly with the labelled lists in \cite{P4}. We keep all labels since exchanging 1 and 2 changes the metric limit. For vertex 3, the same incidences as in Section 4 hold by the supplied checks. Sections 4--5 apply verbatim with $A_2=q,A_3=0$: $c$ stays positive at finite stages, $d_2$ stays bounded away from zero, $z^*=q(r+s)>0$ for $r>|s|$, and $A_2+A_3>0$ suffices in the last inequality. The missing-coordinate test with $l=3$ is not needed in these sections.

For vertex 1 use \cite[Section 4]{P4}. After exchanging extras, the triangle $(2,3,-4)$ is present and $-5$ projects inside the triangle $(-1,2,-4)$ by its three-face star. At the upper unit normal of $(2,3,-4)$, the deficit of $-1$ is at most $4\eta z$ by the rim combination. That of $-5$ is at most the same since its upper lift dominates the convex combination at its projection. Here $z\to0$ and the limiting normal is proportional to $(-1,1,1)$. Moving by $-(z/2)e_2$ stays upper and raises all four differences from $B$ for $-1,3,-4,-5$ by at least $qz/2$ eventually, since their derivatives tend uniformly to $2q$. This excludes vertex 1.

\section{The open edge}
The unique edge lift contains $(1,2,-3)$, $(3,-4,-5)$ and $(1,3,5)$. The star of $-5$ consists of $(2,-4,-5),(2,3,-5),(3,-4,-5)$. Define $\delta_+=d_2+c-d_1$, $\delta_-=d_1+c-d_2$, $m=\min(\delta_+,\delta_-)$, both gaps positive and tending to zero.

The triangle $(1,2,-3)$ cuts off $-3$ in projection. Its interior contains no other vertices, and the reflected region is empty too by symmetry of the vertex set. Thus both extras project strictly inside the diamond spanned by $\pm1,\pm2$. Write
\[
 p_i=(1-u_i)e_1+v_i e_2+\tau_i d,\qquad
 U_i=u_i+v_i>0,\qquad i=4,5 .
\]
Indeed $|1-u_i|+|v_i|<1$ and $|\tau_i|\le\eta$ by both lift comparisons. Thus $(u_4,v_4)\to(0,0)$ and $(u_5,v_5)\to(t,-t)$.

Normalize the upper normals $N_+,N_-$ of $(3,-4,-5),(1,3,5)$ to maximum score one. The limiting triangles are nondegenerate since $0<t<1$, so $N_\pm\to(\mp1,\pm1,1)$. Put $z_\pm=d\cdot N_\pm$. In either case the two corresponding signed rim scores on axes 1 and 2 are $1-O(\eta z_\pm)$ by the rim combination of signed label 5, with both limiting weights positive. The third score is one. Taking products with $d$ gives $z_\pm\sim\delta_\pm$ since the coefficient of $z_\pm$ on the right tends to zero. At either normal an active signed extra $\sigma i$ has
\[
 1=(1-u_i)(1+h_1z_\pm+O(\eta z_\pm))
 -v_i(1+h_2z_\pm+O(\eta z_\pm))+(\sigma\tau_i-h_i)z_\pm .
\]
Consequently $(1+h_1z_\pm)U_i=O(\eta z_\pm)$, whence $U_4=O(\eta\delta_+)$ and $U_5=O(\eta m)$.

Take the convex combination of $N_+$ and $-N_-$ of axial product zero, giving the first weight $z_-/(z_++z_-)$. Its threshold is at most one. With $Z_0=2z_+z_-/(z_++z_-)$ the scores of $-1,2$ are $1+(1+o(1))Z_0$. Those of $-4,-5$ are $1-U_i+(1+o(1))Z_0$ by the diamond formulas and $U_i\to0$. Four-label exclusion therefore forces $U_4\ge(1-o(1))Z_0$, since $Z_0\ge(1-o(1))m$.

Use the projected basis ordered as $2,1$. By the three incident faces, the projected point $-5$ is strictly inside the triangle with corners $2,3,-4$. Give those corners weights $1-b-r,b,r$ respectively. Then
\[
 (-v_5,u_5-1)=(1-b-r)(1,0)+b(-d_2/c,-d_1/c)+r(-v_4,u_4-1).
\]
Applying $1-x+y$ and $-y$ separately gives exact identities
\[
 U_5=b\delta_+/c+rU_4,\qquad 1-u_5=bd_1/c+r(1-u_4).
\]
Consequently
\[
 U_5-(1-u_5)U_4=b(\delta_+-d_1U_4)/c+r u_4 U_4>0 .
\]
Indeed $U_4/\delta_+=O(\eta)$, and $b,r,c,u_4,U_4$ are positive. This only uses signs at each finite stage, even if a weight tends to zero. Since $1-u_5\to1-t>0$, the result contradicts $U_5=o(m)$ and $U_4\ge(1-o(1))m$.

\section{Copies of the first and second rim vertices}
We adapt Sections 5--8 of \cite{P4}, reproducing the estimates to specify which are invariant under exchange. All local symbols are reset, and $q$ continues to denote the limiting positive axis coordinate. Assume henceforth $p_5\to e_2$. We first locate the smaller of two positive gaps
\[
 \delta_+=d_2+c-d_1,\qquad\delta_-=d_1+c-d_2 .
\]
Write $m=\min(\delta_+,\delta_-)$ and $D=\max(\delta_+,\delta_-)$. Then $m+D=2c$.
\paragraph{The two mixed faces.}
We give a short derivation of the gap comparison in \cite[Section 5]{P4} for $d\to(q,q,0)$. It will not require the limiting matrix $G$. Projection of the face $(1,2,-3)$ cuts off the corner $-3$ of the hexagon. No extra vertex lies in that triangle, hence none lies in its reflection. By general position the extras lie strictly in the remaining diamond with vertices $\pm1,\pm2$. Comparing opposite lifts as in Section 7 yields, for $j=3-i$,
\[
 p_{i+3}=(1-u_i)e_i+v_i e_j+\tau_i d,\qquad
 |1-u_i|+|v_i|<1,\quad |\tau_i|\le\eta .
\]
Thus $u_i,v_i\to0$, $|v_i|<u_i$ eventually and $U_i=u_i+v_i>0$.

Appendix B gives one full face in each of the limiting facets with normals $(-1,1,1)$ and $(1,-1,1)$. The first uses $-4$, the second $-5$, and both use 3. Normalize the corresponding outward normals $N_\pm$ to maximum score one. They converge to the displayed vectors since the three limiting points span the facet and its limiting lift has support value one. Write $z_\pm=d\cdot N_\pm$. At either normal the associated signed rim labels have deficits $D_i$ from one bounded by $(2+o(1))\eta z_\pm$. Indeed, for a missing rim point the replacing copy has a projected combination with weight tending to one at that point, and the total weighted deficit is at most $2\eta z_\pm$ as in Section 3. For label 3 the deficit is zero.

Taking the scalar product with $d$ now gives
\[
 z_\pm=\delta_\pm+(\mp d_1h_1\pm d_2h_2+c h_3+O(\eta))z_\pm ,
 \qquad z_\pm\sim\delta_\pm .
\]
The coefficient tends to zero even when one gap is much smaller. For each active copy with sign $\sigma$ at $z=z_\pm$, substitution into the score gives
\[
 (1+h_i z)U_i=
 (h_i-h_{i+3}+\sigma\tau_i+v_i(h_i-h_j))z
 -(1-u_i)D_i+v_iD_j .
\]
It follows that $U_i\le(2+o(1))\eta z$ at each occurrence.

\paragraph{Choosing the smaller side.}
The combination $(z_-N_+-z_+N_-)/(z_++z_-)$ is horizontal, has first coordinate tending to $-1$ and threshold at most one by convexity. Put $Z_0=2z_+z_-/(z_++z_-)$. As in Section 7, the rim products for $-1,2$ are $1+(1+o(1))Z_0$ and those for $-4,5$ are $1-U_i+(1+o(1))Z_0$. These relative errors follow by weighting each deficit by the opposite axial product divided by $z_++z_-$. Consequently
\[
 (1-o(1))\frac{2mD}{m+D}\le\max(U_1,U_2)\le(2+o(1))\eta D .
\]
Thus $m=o(D)$, $Z_0\sim2m$ and the smaller side cannot use both copies. Fix the smaller side on a subsequence. Exchange 1 with 2 and 4 with 5 simultaneously if needed so that $m=\delta_+$ and $D=\delta_-$. The limiting metric is tracked separately in Section 10. The eight remaining lifts are rows $11,13,14,16,17,18,19,20$ of the P3 table \texttt{open19.csv}, counted from one after the header. Each contains $(2,3,-4),(1,-2,-5),(1,2,-3)$. We have
\[
 U_1=O(\eta m),\qquad (2-o(1))m\le U_2=O(\eta D).
\]

\section{A direction with three controlled scores}
\paragraph{The common tie.}
From now on use $X=S_1$ and $Y=S_{-2}$ as linear forms. Thus for $V=(r,s_2,k)$ and $z=d\cdot V$, $X(V)=r-h_1z$ and $Y(V)=-s_2-h_2z$. We test qualification only when $z>0$ in what follows. The diamond formulas give
\[
 S_4=(1-u_1)X-v_1Y+b_1z,\qquad
 S_{-5}=(1-u_2)Y-v_2X+b_2z ,
\]
where
\[
 b_1=(1-u_1)h_1-v_1h_2+\tau_1-h_4,\quad
 b_2=(1-u_2)h_2-v_2h_1-\tau_2-h_5.
\]
Let $C^\star$ be the upper normal of $(1,-2,-5)$ at maximum score one, $Z=d\cdot C^\star$. Since $X=Y=S_{-5}=1$, we have $b_2 Z=U_2$. As in Section 8, $0<b_2\le(2+o(1))\eta$. Hence $m=o(Z)$. Also
\[
 [1-d_1h_1+d_2h_2]Z=d_1-d_2+c C^\star_3,\qquad C^\star_3\le1+h_3 Z,
\]
so $Z\le(1+o(1))D$ and $C^\star$ stays bounded.

\paragraph{A lower bound for $b_1$.}
At an upper normal for 4 of maximum score one, $X,Y\le1$ and $Y\ge-1-2h_2z$. If $v_1\le0$, then $b_1z\ge U_1$. If $v_1>0$, then $b_1z\ge u_1-v_1-2v_1h_2z$. Since $|v_1|<u_1$, in both cases $b_1\ge-O(U_1)$.

\paragraph{The three normals.}
Write $N=N_+$, $F=N_-$, $p=d\cdot N\sim m$ and $H=d\cdot F\sim D$. In particular $Z/H\le1+o(1)$.
Take the upper normal $W$ of $(1,2,-3)$ scaled to first coordinate one, possible since label 1 has positive score. With $z_W=d\cdot W$,
\[
 W=(1,1+(h_2-h_1)z_W,-1-(h_3-h_1)z_W),\qquad
 z_W=\frac{d_1+d_2-c}{1-d_2(h_2-h_1)+c(h_3-h_1)} .
\]

Thus $W\to(1,1,-1)$, $z_W\to2q$ and $s=X(W)\ge B(W)>0$, with $s\to1-2q>0$.
The gap bounds give $m=O(U_2)$ and $p=o(Z)$. Specifically $p/Z=O(U_2/Z)=O(b_2)$, with $b_2\to0$. All estimates below allow $Z/H\to0$. For $D_1=1-X(F)$, either 1 occurs in the minus face and $D_1=0$, or 4 occurs there. In the latter case $b_1Z\le U_1$ at $C^\star$. With $\lambda=Z/(2H)$ we have
\[
 (1-u_1)\lambda D_1
 = b_1 Z/2-\lambda U_1+\lambda v_1(1-Y(F))
 \le U_1/2+O(\eta Z U_1).
\]
Indeed $0\le1-Y(F)=O(\eta H)$ and $v_1\le U_1$ even when $v_1<0$. We thus control the weighted deficit directly, $0\le\lambda D_1=O(U_1)=o(m)$, without estimating $H/Z$.

\paragraph{Tilting the normal.}
Set $\lambda=Z/(2H)$ and $\alpha=1-\lambda$, so $\alpha\ge1/3$ eventually. Define
\[
 V=-\alpha N+\lambda F,\qquad E=V-U_2 W.
\]
Since $p=o(Z)$ and $U_2=b_2 Z=o(Z)$, we have $d\cdot E=Z/2+o(Z)>0$. Write $L_5=S_{-5}-X$. At $-N$, the rim deficits give $X=1+2h_1p-O(\eta p)$ and $Y-X=O(\eta p)$. The identity
\[
 L_5=(1-u_2)(Y-X)-U_2X+b_2z
\]
therefore gives $L_5(-N)=-U_2+o(U_2)$. Here $m=O(U_2)$ and $b_2p=o(U_2)$. We have $L_5(F)=D_1$ and $L_5(W)\to-2$. Define nine local scalars, the last one ($o_E$) only after the score comparison below. First put
\[
 x=\frac{X(-N)-1}{m},\quad y=\frac{L_5(-N)}{U_2},\quad w=-L_5(W),
 \quad j=\frac{\lambda D_1}{m},\quad r_0=\frac{m}{U_2}.
\]
Thus $x\to2$, $y\to-1$, $w\to2$, $j\to0$ from nonnegative values, and $0<r_0\le1$ eventually. We have $X(V)=1+m(\alpha x-j)$, so $h_E=X(E)\to1$. Also
\[
 l_E=\frac{d\cdot E}{Z}=\frac12-\alpha\,\frac pZ-b_2z_W\longrightarrow\frac12 .
\]
Fix $\epsilon=1/16$. Eventually $1/3\le\alpha\le1$, $0\le j\le\epsilon$ and $x,y,w,h_E,l_E$ lie within $\epsilon$ of their respective limits. Linearity and $b_2Z=U_2$ give
\[
 \begin{aligned}
 T_E&=\frac{L_5(E)}{U_2}=\alpha y+jr_0+w\ge 7/8,\\
 R_E&=\frac{(1-u_2)(Y-X)(E)}{U_2}=T_E+h_E-l_E\ge5/4.
 \end{aligned}
\]
These inequalities use no estimate on $o_E$. Thus $Y(E)$ and $S_{-5}(E)$ strictly exceed $X(E)$. Since $v_1\le U_1$, $b_1\ge-O(U_1)$ and $E$ stays bounded,
\[
 S_4(E)-X(E)=-U_1 h_E-v_1(Y-X)(E)+b_1(d\cdot E)\ge-O(U_1).
\]
If $X(E)\ge B(E)$, four-label exclusion forces $S_4(E)<B(E)$. In either case
\[
 o_E=\frac{(X(E)-B(E))_+}{m}=O(U_1/m)=O(\eta).
\]
We may now impose $0\le o_E\le\epsilon$. It follows that
\[
 C_E=\alpha x-j-o_E\ge \frac{31}{48}-\frac18=\frac{25}{48}.
\]

\paragraph{A supporting vector.}
Define
\[
 A=-G^TN,\quad B_f=G^TF,\quad w_0=G^TW,\quad e=G^TE/B(E),
 \qquad a=1-e\cdot A,\quad f=1-e\cdot B_f .
\]
Since $\|A\|,\|B_f\|\le1$, both $a,f$ are nonnegative. At $E$ we have
\[
 B(E)=e\cdot G^TE=1-\alpha a-\lambda f-U_2 e\cdot w_0 .
\]
Use $X(E)=1+m(\alpha x-j)-U_2s$ and $X(E)-B(E)\le m o_E$. Then
\[
 \frac m2+\frac a3+\frac{Z f}{2H}
 \le m C_E+\alpha a+\lambda f\le U_2(s-e\cdot w_0).
\]
Put $L_*=(m+a)/Z+f/H$ and $K_*=\|G^T(F+N)\|^2$. Dividing by $Z>0$ gives
\[
 0<L_*\le C_0 b_2(s-e\cdot w_0)\le 2C_0 b_2s,\qquad C_0=3 . \tag{2}
\]
In particular the term $f/H$ retains a fixed positive coefficient even if $\lambda\to0$.
Since $\|e-A\|^2\le2a$ and $\|e-B_f\|^2\le2f$, we have $K_*=\|B_f-A\|^2\le4(a+f)=O(DL_*)$ using $Z,H=O(D)$.

\section{The sign of the inner product}
We show that $s-e\cdot w_0$ in (2) can be bounded by the slack $g_0=s-B(W)$ and an error that can be absorbed.
\paragraph{The opposite full face.}
In each row take the actual triangle with limits $e_1,e_2,e_3$. Its labels are
\[
\begin{array}{c|c}
 11,14,17,20 &(3,4,5)\\
 16,19 &(2,3,4)\\
 13,18 &(1,3,5).
\end{array}
\]
Scale its normal $P$ to $d\cdot P=z_W$. Then $P\to(1,1,1)$. Indeed any limiting unit normal supports the translated octahedron on the face containing all three vertices, and the limiting axial product is positive. Write $s_P$ for its maximum score, and $\Delta=P-W$. For $i\in\{1,2\}$ and $j=3-i$, a copy $i+3$ in this triangle satisfies
\[
 u_i P_i-v_i P_j\le(\tau_i+h_i-h_{i+3})z_W\le2\eta z_W ,
\]
by comparison with its rim label. If $v_i\le0$ this gives $u_i=O(\eta)$. Otherwise $u_i\le U_i=O(\eta D)$ by Section 8. In either case $|v_i|<u_i$.

Let $a_i=s_P-S_i(P)$ for $i=1,2$. If the rim label itself occurs then $a_i=0$. Otherwise the copy cannot exceed that rim label at $W$, where both rim labels attain $s$. Since the axial products agree,
\[
 0\le a_i\le u_i|\Delta_i|+|v_i||\Delta_j| .
\]
The same upper bound holds for $s-S_{i+3}(W)$ in this latter case.

Since $\Delta_i=s_P-s-a_i$ for $i=1,2$, the two increments differ by at most $O(\eta)\max_{i=1,2}|\Delta_i|$. Together with $d\cdot\Delta=0$, $\Delta_3\to2$, this gives
\[
 \Delta_1,\Delta_2=-(1+o(1))D/(2q),\qquad s_P=s-(1+o(1))D/(2q) ,
\]
where $D\sim2c$. Indeed their weighted average is $\bar\Delta=-c\Delta_3/(d_1+d_2)$. Writing $J=\max_{i=1,2}|\Delta_i|$, we have $J\le|\bar\Delta|+O(\eta)J$, so $J=O(D)$ and both increments equal $\bar\Delta+O(\eta D)$. Every listed triangle uses at least one copy. At $W$ this copy must score strictly below $B(W)$, since $1,2,-3$ already qualify. Thus
\[
                  0\le g_0=O(\eta D).
\]

\paragraph{A transverse distance.}
Let $v=c_3-(u\cdot c_3)u$, so $\|v\|=R>0$ since $Tc_3=e_3$ and $Tu=d$ are independent. The pullback gives
\[
 \langle G^T(F+N),v\rangle
 =M\big[F_3+N_3-(u\cdot c_3)(H+p)\big].
\]

Bounded centers make the bracket tend to two. Cauchy--Schwarz now gives $M/R=O(\sqrt{DL_*})$. In the orthonormal frame starting with $u,v/R$, the first two entries of $G^TQ$ for bounded $Q$ are
\[
 M(d\cdot Q),\qquad (M/R)\big(Q_3-(u\cdot c_3)d\cdot Q\big).
\]
They are $O(\sqrt{DL_*})$ since $R$ is bounded above. This applies to $A,w_0$ and hence also to $e$ by $\|e-A\|^2\le2a$. Each component of $e\times w_0$ thus has at least one small factor in each product. Since $\|w_0\|=s-g_0\to1-2q>0$, we get
\[
 \|w_0\|-|e\cdot w_0|=
 \frac{\|e\times w_0\|^2}{\|w_0\|+|e\cdot w_0|}
 =O(DL_*/s)=o(D)
\]
by (2), without a lower bound on $R$.

\paragraph{The two orientations.}
Here $e\cdot G^T(F+N)=a-f=O(DL_*)=o(D)$ by (2). Since $\|e-A\|\to0$, $Ge\to \xi$, where
\[
 \xi=(1-q,-q,0)\quad\text{or}\quad \xi=(q,q-1,0).
\]
Indeed before exchange the product of $g$ with the limiting $-N$ is one. Exchange replaces $g$ by $(-q,1-q,0)$ with product minus one, reversing the sign in $G(-G^TN)$.

Eliminate the third coordinate exactly. Put $J_0=F+N$, $\kappa=\Delta_3/(J_0)_3\to1$. The mixed estimates of Section 8 give $J_0=(D+o(D),-D+o(D),2+o(1))$ since $H\sim D$ and $p=o(D)$. Hence
\[
 \frac{\Delta-\kappa J_0}{D}\longrightarrow
 (-1/(2q)-1,\,1-1/(2q),\,0).
\]
As $e\cdot G^TJ_0=o(D)$, this expression only requires convergence of $Ge$, with no rate. If $e\cdot w_0\le0$ along a subsequence, the transverse estimate and $g_0=o(D)$ give $e\cdot w_0=-s+o(D)$. Therefore
\[
 \frac{e\cdot G^TP+s_P}{D}\longrightarrow
 \xi_1(-1/(2q)-1)+\xi_2(1-1/(2q))-1/(2q).
\]
The limit is $-1/q$ or $-2$, both strictly negative, contrary to $B(P)\le s_P$. Thus the sign is positive eventually, and (2) gives
\[
 L_*\le C_0 b_2 g_0+C_1 b_2(D/s)L_*,\qquad L_*=O(b_2g_0)
\]
since $s\to1-2q>0$. More explicitly, eventually $C_1 b_2 D/s\le1/2$, hence $L_*\le6b_2g_0$. This estimate is along the fixed subsequence and does not require uniformity in $q$.
\section{The final comparison}
The proof will follow from the single estimate
\[
                      |v_1|=O(U_1/U_2). \tag{3}
\]
If $v_1\ge0$, then $v_1\le U_1$, so assume $v_1<0$. For rows 11, 14, 16, 17, 19 and 20, label 4 occurs at $P$. At this normal $Y-X\to-2$ and
\[
 0\le S_4-X=-U_1X-v_1(Y-X)+b_1z_W.
\]
Since $S_4(C^\star)\le1$ gives $b_1\le U_1/Z$, we get $|v_1|=O(U_1/Z)$, which implies (3) by $U_2=b_2 Z$.

Row 13 contains $(1,2,4)$. Take its normal $P'$ scaled to $d\cdot P'=z_W$. Every limiting unit normal supports the limiting lifted hull at the first two vertices and is proportional to $(1,1,k)$ for $|k|\le1$. Its axial product stays positive. Hence $P'$ is bounded and its first two coordinates tend to one. Again $Y-X\to-2$ and $S_4=X$, so the preceding bound applies.
\paragraph{A supporting line in the projection.}
Project along $d$ in the basis of the first two rim vertices by
\[
 \pi(x,y,k)=(x-d_1k/c,\ y-d_2k/c).
\]
This map is defined at every finite stage since $c>0$. The only actual triangles incident to 4 in row 18 are
\[
 (1,3,4),\qquad(1,4,-5),\qquad(3,4,-5).
\]
Thus the projected vertex 4 is interior to the triangle of $1,3,-5$. Indeed its three incident triangles surround it in the embedded projected disk and their outer edges form the three sides. The projected points are
\[
 \pi(p_4)=(1-u_1,v_1),\quad \pi(p_1)=(1,0),\quad
 \pi(p_3)=(-d_1/c,-d_2/c),\quad \pi(p_{-5})=(-v_2,u_2-1).
\]
For the affine function $f(x,y)=1-x+y$, the values of $f(x,y)+U_2y$ at the three corners in that order are
\[
             0,\qquad (D-d_2U_2)/c,\qquad u_2 U_2 .
\]
The last two are strictly positive eventually since $U_2/D=O(\eta)\to0$ and $u_2>0$. Moreover the last two corners have negative second coordinate. Convexity therefore gives
\[
             v_1<0,\qquad 0<-v_1 U_2<U_1 .
\]
No uniform bound on the barycentric weights or on $1/c$ was used.

This proves (3) in row 18 as well.

\paragraph{Conclusion.}
At $W$ the three labels $1,2,-3$ already qualify, so $S_4(W)<B(W)$. Since $b_1\ge-O(U_1)$, equation (3) gives
\[
 0\le g_0<s-S_4(W)\le O(U_1+|v_1|)=O(U_1/U_2).
\]
Consequently
\[
 0<m/Z\le L_*=O(b_2U_1/U_2)=O(U_1/Z)=O(\eta m/Z).
\]
Both $m$ and $Z$ are strictly positive at each finite stage. Cancelling $m/Z$ therefore gives $1\le C\eta$ for a fixed $C$, contradicting $\eta\to0$ even if $m/Z\to0$. This finishes the exclusion of type $(1,2)$. All possible limits have now been excluded, proving Theorem 1.\hfill$\square$

\section{A power law for the least required radius}
Normalize by the smallest half-length $h_{\min}>0$. This dilation multiplies every weight and the margin by $1/h_{\min}$ and preserves the optimal families. Set
\[
 t=\frac{\max_i h_i}{h_{\min}}-1,\qquad
 R_*=\frac{\max_i\|c_i\|}{h_{\min}} .
\]
For $t>0$ let $F(t)$ be the infimum of $R_*$ over all inputs of spread exactly $t$ with a positive margin and a unique optimum of size twelve. The other three lengths are free between the extremes. The origin is fixed.
\begin{cor}
There exist $C>0$ and $\alpha\in\mathbb Q_{>0}$ such that
\[
 F(t)\sim C t^{-\alpha}\qquad(t\downarrow0).
\]
\end{cor}
\begin{proof}
The example in Section 1 and \cite[Theorem 19]{P3} make the feasible set nonempty for each $t>0$. By the margin identity, a unique optimum cannot have zero value since all weights are nonnegative and there are multiple detecting sets (for instance the four reversal classes on any three fixed indices). Theorem 1 gives $F(t)\to\infty$ by applying it at every fixed radius after normalization.

The graph of $F$ is semialgebraic by the first-order form of Tarski--Seidenberg \cite[Theorem 2.6]{Coste}. Here are details to accommodate strict uniqueness and possible nonattainment. Fix $h_{\min}=1$. Each face weight squared is the minimum squared norm of a convex combination of its six signed endpoints. This is specified by existence of simplex coefficients giving that value and a universal lower bound on the same simplex. Nonnegative square roots, unit axes and maxima of the five center norms are polynomially definable. Among the finitely many detecting sets, require a size-twelve winner with positive value and strict inequalities against every competitor. A graph point $(t,y)$ requires $y$ to be a lower bound on feasible radii at $t$, and for every $\epsilon>0$ a feasible radius below $y+\epsilon$.

For completeness, a polynomial relation gives the leading power directly. In a quantifier-free description discard identically zero polynomials. At every graph point some remaining polynomial must vanish, since otherwise all signs would persist on a neighborhood and the graph would have interior. Their product gives a nonzero polynomial $\sum c_{ij}t^iy^j$ vanishing at $y=F(t)$. Combine like monomials. Near zero $F(t)>0$, so the largest absolute term is at most the sum of the others. Among $n$ terms, some other term has magnitude at least $1/(n-1)$ times the largest. The finitely many choices of such ordered pairs give semialgebraic subsets of the positive $t$-axis. One pair works throughout a sufficiently small interval $(0,t_0)$, because a semialgebraic subset of the line is a finite union of points and intervals, as follows by splitting at polynomial roots.

Write the two indices as $(i,j),(k,l)$. Their magnitudes are comparable, so $j\ne l$ since otherwise $t^{i-k}$ would stay bounded above and away from zero for distinct $i,k$. Thus $t^\alpha F(t)$ is bounded above and away from zero for $\alpha=(i-k)/(j-l)$. Divergence implies $\alpha>0$. This normalized function is semialgebraic because the exponent is rational and $t>0$. If its lower and upper limits differed, a level strictly between them would give two disjoint semialgebraic sets of arguments both accumulating at zero, each necessarily containing an initial interval. This is impossible. The common limit is $C>0$.
\end{proof}
This describes the lower envelope. Every feasible radius is eventually at least $(C/2)t^{-\alpha}$, and radii within one unit of the infimum have the same leading asymptotic. We determine neither constant nor exponent numerically. Arbitrary realizations need not follow the envelope.

\appendix
\section{An independent enumeration for the two open edges}
For edge $1\bar j$, $j=2,3$, the carrier of 4 is 1. The test here uses cofaciality, exclusion of simultaneous $-1,-2$ and nonoverlap. It uses no missing-rim derivative tests. Generate the cofacial triples modulo reversal with first label positive. Split their binary boundary columns into two groups. Pair subsets with identical boundary sums across groups, keeping nonempty unions. Keep size twelve with odd alternating count and no nonempty proper subcycle. This last test follows from uniqueness since either a proper cycle or its complement detects.

For each support test all $2^{12}$ orientations using bit masks. Require degree one on the six actual mixed rim edges, degree zero or two elsewhere and at least three triangles per signed interior vertex. The upper test discards a face with both negative first and second carriers. For overlap, put the edge point at the midpoint. In each octahedral facet, test rays given by its sign vector with the magnitude at 1 or $j$ doubled. In a split facet these rays sample the two open pieces, and in every other facet every nondegenerate triangle covers the entire facet. This works for all interior parameters because moving the split point along the edge preserves the whole-piece incidences. The tests use integer determinants, with all point coordinates doubled.
\[
\begin{array}{c|rrrrr}
 j&\text{columns}&\text{minimal detecting 12}&\text{oriented}&\text{upper}&\text{no overlap}\\\hline
 2&21&30&8&4&1\\
 3&21&30&8&4&1
\end{array}
\]
The two unique survivors both contain $(3,-4,-5)$. For $j=2$ the survivor also contains $(2,-4,-5)$. The script \texttt{audit.py} constructs both sets before reading the reference tables. Its intermediate counts use the minimality test before orientation. The $j=2$ output agrees with the edge completion in Section 6 and the $j=3$ upper lifts agree with the copy-1 rows of \texttt{lifts19.csv} from \cite{P3}.

\section{Checking the final branches and the scale estimates}
The script \texttt{eight.py} independently reconstructs type $(1,2)$ by binary elimination on the 28 cofacial reversal classes. The nullity is 15. Among the $2^{15}$ cycles, 3672 detect with size twelve and 1584 of these have restricted nullity one. Assign signs to each selected triangle, checking the carrier filters of Section 6, full-facet multiplicities, rim and interior edge counts and interior degrees. This gives twelve lifts, classified before reading the P3 row identifiers.

Normalize to the smaller plus gap, allowing the simultaneous exchange. In four lifts the plus face contains both copies, ruled out in Section 8. The other eight have the three incidences listed there. In six of these, the full positive face uses 4. Of the remaining two, one uses $(1,2,4)$ and the other has exactly the three triangles at 4 used in Section 11. These are the branches \texttt{P}, \texttt{tie} and \texttt{star} in \texttt{branches.csv}. Exchange permutes the original twelve lifts.

The three expressions $T_E,R_E,C_E$ of Section 9 are affine separately in each variable. Their minima on the closed product of the nine intervals occur at corners by successive one-variable minimization. The 512 exact rational evaluations in \texttt{bounds.csv} use the order $\alpha,x,y,w,j,r_0,h_E,l_E,o_E$. The first two expressions do not depend on the last coordinate. The corner check certifies the displayed bounds on this box, not entry into it or a numerical threshold for the segment lengths.

\section{Excluding a quadrilateral rim}
\subsection{Statement and reduction}
Notation in this appendix is local. Label 1 will denote the single interior lift in the case of two doubled labels.
\begin{prop}
Suppose the centers are uniformly bounded, $h_i\to1$, $M>0$ at each stage, and the maximizing detecting family is unique with twelve faces. In the generic upper disk of \cite[Section 18]{P3}, a quadrilateral projected rim cannot persist along a subsequence.
\end{prop}
We use the upper disk and the beginning of \cite[Section 23]{P3}, stopping before its conclusion about the number of rim labels. The generic centers are those chosen in Section~2, with displacements smaller than the minimum of $1/n$, half the margin, and one third the gap to all other detecting families. The face weights are 1-Lipschitz for maximum center displacement, so the winner persists. All statements concern the generic sequence after this choice. Fix the combinatorics on a subsequence.

If the rim has $2k$ vertices, $r$ interior vertices and $b$ labels with both signs interior, the upper surface has $2k+2r-2$ triangles and $r\le5-k+b$. Its reduction detects and attains the margin. Thus $b\ge2$. With $k=2$ and $b=2$ we must have $r=5$. With $b=3$ all nonrim labels are doubled.

\paragraph{Why one more basis vector is available.}
Send a maximum absolute determinant triple of centers to the basis by $A$. All transformed centers are bounded by Cramer's rule and $A^{-1}$ is bounded. For the closed unit ball $\mathbb B$, support comparison gives
\[
 MA\mathbb B+[-h_{\min},h_{\min}]Au\ \subseteq\ \operatorname{conv}\{\pm Ac_i\}.
\]
Thus $Au$ is bounded and bounded away from zero. A projected doubled center is a convex combination of projected signed rim centers. Before applying $A$, the corresponding axial discrepancy is at most $\eta=\max h_i-\min h_i$ in absolute value: compare both upper lifts with the combination and its reflection. Hence doubled centers limit into the rim hull after $A$. For $b=3$ this contradicts full dimension. For $b=2$, the one remaining label can supply the third dimension. Call its actual upper sign 1, the rim labels 2 and 3, and the doubled labels 4 and 5. In particular the twelve triangles are distinct modulo reversal, since any cancellation shortens the disk support.

After the map $A$, the three chosen centers $1,2,3$ have independent limits because their span in the limit contains the limiting center hull. We can therefore use the map $T$ taking them to $e_1,e_2,e_3$. Write
\[
 p_i=Tc_i,\quad p_{-i}=-p_i,\qquad d=Tu,\qquad G=MT.
\]
Use stars for limits after refinement. We have $d^*\ne0$, and
\[
 Q=G^*\mathbb B+[-1,1]d^*\subseteq P=\{x:\|x\|_1\le1\}.
\]
Here $P$ is the limiting signed center hull. The hull of the lifted points $p_i+(1-h_{|i|})d$ tends to $P$. In particular the limiting vertices of every actual triangle lie on one common facet. Each doubled center lies on the boundary of the equatorial diamond $\operatorname{conv}\{\pm e_2,\pm e_3\}$ in the limit, since its interior is interior to $P$.

\paragraph{Strict finite orientation.}
Projection of label 1 is strictly inside the diamond, so $|d_1|>|d_2|+|d_3|$ and its axial height above the rim plane is $1/d_1$. A negative height would be bounded away from zero and could not be compensated by $\eta$. Thus $d_1>0$ eventually. Write
\[
 p_i=x_i e_2+y_i e_3+\tau_i d,\qquad
 |x_i|+|y_i|<1,\quad |\tau_i|\le\eta,\qquad i=4,5 .
\]
Use signed coordinates for negative labels as well. The projected apex 1 has coordinates $(-d_2/d_1,-d_3/d_1)$.

\subsection{Contacts and horizontal tests}
For $V=(s,r,k)$ put $z=d\cdot V$, $S_i=V\cdot p_i-h_{|i|}z$ and $B=\|G^TV\|$. For $z\ge0$ the maximum signed score is at least $B$, by pulling back the normal by $T^T$. Four distinct absolute labels cannot simultaneously score at least $B$ at a nonzero such normal. Their four triples would all qualify, so toggling their tetrahedral boundary, a cycle of even alternating parity, would give another optimum.

Two doubled points in interiors of different, nonopposite edges cannot share an actual triangle, by cofaciality. Each signed interior vertex is incident to at least three triangles and at most two can use the apex with that vertex. Thus for each sign of 4 there must be a triangle with the two rim endpoints of its own edge. These two triangles cancel modulo reversal, impossible. Otherwise some signs of the two points lie on one closed equatorial edge. Every such common edge meets $Q$. Indeed, if missed, its endpoints and the two extra labels give four qualifying triples by separation: their moving center hulls miss $G\mathbb B+[-h_{\max},h_{\max}]d$, which suffices by pulling back to the original frame.

Sign the rim so that a common edge is $[e_2,e_3]$ and $d_2^*+d_3^*\ge0$. For the latter choice one may pass to the antipodal common edge and reverse both rim coordinates, signing the copies accordingly. The two adjacent normals have products of opposite strict signs with $d^*$ unless $d_1^*=d_2^*+d_3^*$, by finite dominance. Opposite strict signs preclude contact since the same decomposition of a contact point would have to use both ends of the segment summand. Hence
\[
 d^*=(q,a,b),\quad q=a+b>0,\qquad a,b\ge0,\qquad q\le1/2.
\]
The signs of small finite coordinates need not agree with the limiting ones.

\paragraph{Horizontal slack.}
Consider any common edge $[e_2,\sigma e_3]$ with $\sigma=\pm1$ after signing as needed. Put $R=(1,-1,-\sigma)$ and $\delta=d_1-d_2-\sigma d_3>0$. At the negative edge, $R$ and $R'=(-1,-1,-\sigma)$ support $Q$ at the same point. Here $R\cdot d^*=0$, $R'\cdot d^*=-2q$. The support function of $P$ has value one at both normals. The segment summand must take its negative endpoint since $R'\cdot d^*<0$. In a decomposition $G^*w-d^*$ of that point we have $w=(G^*)^TR$, a unit vector since the support in direction $R$ is one. Consequently $(G^*w)_1=q$. This is the limiting first derivative of $B$ in coordinate 1 at normals tending to $R$, because $G^TR$ has limiting norm one. In particular the derivative converges uniformly on any shrinking segment with both endpoints tending to $R$.

Take a normal $N$ tying $1,-2,-\sigma3$ at score one, with coordinates
\[
 (1+h_1z,-1-h_2z,-\sigma(1+h_3z)),\qquad
 z=\delta/(1-h_1d_1+h_2d_2+\sigma h_3d_3)\sim\delta .
\]
Every signed rim score is at most one. The projected representation and $|\tau_i|\le\eta$ bound every extra score by $1+2\eta z$. Thus $B(N)\le1+2\eta z$. Put $m=1+h_2z$ and
\[
 V_k=(-(d_2+d_3 k)/d_1,1,k).
\]
An exact comparison, using $d\cdot V_k=0$, gives
\[
 N+mV_\sigma=\frac{z}{d_1}(1-\sigma d_3(h_2-h_3))e_1
       +\sigma(h_2-h_3)ze_3 .
\]
Since $N-mV_\sigma\to2R$ and $(G^*w)_1=q$, polarization gives
\[
 B(N)^2-m^2 B(V_\sigma)^2
 =\langle G^T(N+mV_\sigma),G^T(N-mV_\sigma)\rangle=(2+o(1))z .
\]
Using $m^2=1+(2+o(1))z$ and the upper bound on $B(N)$ yields
\[
 B(V_\sigma)\le1-(2-o(1))\delta . \tag{C1}
\]
In particular if the two signed extra points tend to this edge, their losses $1-x_i-\sigma y_i$ cannot both be below $(2-o(1))\delta$, since $2,\sigma3$ already score one.

\paragraph{A projection estimate.}
For any signed doubled point, the maximum weight of apex 1 in a projected combination with the four rim vertices is at most $2\eta d_1$. Indeed, a weight $\lambda$ gives axial height $\lambda/d_1$ before subtracting half-lengths. The upper lift of the signed point has height $\tau_i-h_{|i|}$, hence $\lambda/d_1\le\tau_i+\eta$. For the point opposite $(x_i,y_i)$, the maximal weight equals
\[
 \min\left(1,\min_{\epsilon,\nu=\pm1}
 \frac{1-\epsilon x_i-\nu y_i}{1-(\epsilon d_2+\nu d_3)/d_1}\right). \tag{C2}
\]
This follows by subtracting the apex contribution in each diamond inequality. Thus a point tending to the open edge $[e_2,e_3]$ satisfies $U_i=1-x_i-y_i=O(\eta\delta)$ for $\sigma=1$, since the other numerators stay positive and denominators are bounded above. Two open points on this edge are excluded by (C1).

\subsection{An open point and a vertex}
Take $p_4^*=e_2$, $p_5^*=(1-t)e_2+te_3$, $0<t<1$. From (C1)--(C2),
\[
 U_4\ge(2-o(1))\delta,\qquad U_5=O(\eta\delta).
\]
The enumeration in Section C.6 gives two possibilities.

In the first, $(-3,-4,-5)$ occurs. Its unit upper normal tends to the direction of $(1,-1,-1)$: the last two coordinates are fixed up to scale by the open edge, and the upper condition forces the first. At its axial product $z>0$ the deficit of $-2$ from the maximum is $O(\eta z)$. Indeed, express the projection of $-4$ by rim weights. Its weight at $-2$ tends to one, and the weighted deficit is at most $2\eta z$ by the axial comparison. In direction $-e_1$ the derivatives of $S_i-B$ for these four labels tend to $2q>0$ by the contact computation. A step of twice the deficit divided by $q$ is $o(z)$, stays upper, and brings all four to threshold, a contradiction.

In the other possibility both $(2,3,4)$ and $(3,4,5)$ occur. Write
\[
 S_i=x_iS_2+y_iS_3+b_i z,\qquad b_i=x_ih_2+y_i h_3+\tau_i-h_i .
\]
Scale the two normals to maximum score one with axial products $z_A,z_B>0$. At the first, $b_4 z_A=U_4$ and $b_5 z_A<U_5$. At the second, $D=1-S_2>0$ and $b_i z_B=U_i+x_iD$ for both $i=4,5$. Strictness follows from four-label exclusion. Dividing the equations gives
\[
 \frac{U_5+x_5D}{U_4+x_4D}=\frac{b_5}{b_4}<\frac{U_5}{U_4},
 \qquad x_5U_4<x_4U_5 .
\]
This contradicts $x_5\to1-t>0$ and $U_5/U_4\to0$.

\subsection{Two vertices}
Both equatorial edges out of a suitable signed vertex now meet $Q$ after choosing the signs of copies separately. Indeed copies at different vertices can be given either relative sign, and coincident copies belong to both incident edges. The adjacent-normal test on both pairs of opposite edges gives $|d_2^*+d_3^*|=|d_2^*-d_3^*|=d_1^*$, hence $d^*=(q,q,0)$ after ordering and signing the rim. For $\sigma=\pm1$ put $w_\sigma=(G^*)^T(1,-1,-\sigma)^T$. At the same contact, $(G^*)^T(-1,-1,-\sigma)^T=(1-2q)w_\sigma$, including the zero case. Subtracting shows $(G^*)^Te_1=q w_\sigma$. Thus the unit vectors coincide, and
\[
 G^*=(q, q-1,0)^T w^T,\qquad B(V)\longrightarrow |r-q(s+r)|.
\]

\paragraph{Both copies at $e_2$.}
Use square coordinates $L=1-x-y$, $R=1-x+y$ on the projected diamond $[0,2]^2$. Write
$l=(d_1-d_2-d_3)/d_1$, $h=(d_1-d_2+d_3)/d_1$.
For each positive copy (C2) gives $L=O(\eta l)$ or $R=O(\eta h)$. By (C1) they cannot use the same alternative. Reflect coordinate 3 to arrange $l\le h$ and denote the two projected copies by $P_0,Q_0$, with
\[
 L_P=o(l),\quad R_P\ge q h,\qquad L_Q\ge q l,\quad R_Q=o(h).
\]
All four coordinates tend to zero. Consider the rim side $L=0$ with endpoints $(0,0),(0,2)$. For either the disk or its reflection through the origin (in physical projection), the only possible third vertices of its incident triangle are $P_0,Q_0$ and the corresponding apex, by cofaciality. The apex is $(2-l,2-h)$ or $(l,h)$.

For a third vertex $(L_Z,R_Z)$ write $\theta=L_P/L_Z$. Strict containment of $P_0$ in the triangle is equivalent to $0<\theta<1$ and
\[
 \theta R_Z<R_P<2-\theta(2-R_Z).
\]
For $Z=Q_0$ or either apex we have $\theta=o(1)$ and $\theta R_Z=o(h)$, using $l\le h$ for the far apex. For explicit bounds take $L_P\le ql/8$, $R_P\le1/2$, $R_Q\le qh$ and $h\le1/2$. Then $\theta\le1/8$ and $\theta R_Z\le qh/4$ (use $L_Z\ge1$ for the far apex and $\theta R_Q\le R_Q/8$ with $R_Q\le qh$ eventually). The upper slack is at least $5/4$. Thus all three alternatives would contain $P_0$ in the interior. Both disks must use $P_0$ as third vertex. Indeed, in the reflected disk we inspect the image of the opposite rim side. Thus the two corresponding original triangles cancel modulo reversal, impossible.

\paragraph{A quadratic test for the other vertex cases.}
Define $F(V)=(r-h_2z)^2-B(V)^2$, and let $\rho>0$ be the norm of its six monomial coefficients. Indeed at $U=(-d_3/d_1,0,1)$ we have $F(U)=-K$, where $K=\|G^TU\|^2>0$ since $G$ is invertible at each finite stage. Hence $K=O(\rho)$ and $K\to0$. Take a subsequential coefficient limit $F/\rho\to P_0'$ of norm one.

If both copies are at $e_3$, fix $r>|s|$. Then $z^*=q(s+r)>0$ and $S_2,B\to r-z^*>0$. For $|k|<r$ only 2 can meet the threshold eventually, giving $P_0'\ge0$. For $|k|>r$, three labels of the sign of $k$ at vertex 3 strictly exceed threshold, so $P_0'\le0$. Continuity forces vanishing on open parts of $k=\pm r$, hence $P_0'=\lambda(r^2-k^2)$ with $\lambda\ge0$. But $P_0'\le0$ on $r=q(s+r)$ by approximation with the moving kernels $r=h_2z$ where $F\le0$ (solve for $s$, since $d_1\to q>0$). Take $k=0,r=1$ there. Thus $\lambda=0$, impossible.
\subsection{One copy at each vertex}
Let $p_4^*=e_2,p_5^*=e_3$. An actual triangle not using 1 whose limiting vertices include $-e_2$ must include the signed rim label of every copy in it. Indeed its limiting normal in maximum norm is $(1,-1,k)$ with $|k|\le1$. The contact derivative in direction $-e_1$ is again $2q$ for each of the four score differences, since $(G^*)^Te_3=0$. As in Section C.3, any missing rim label has deficit $O(\eta z)$, which is impossible.

Section C.6 gives 25 candidates. After simultaneously flipping signs 3 and 5 if needed, each has
\[
 (-2,-3,-4),\qquad (2,3,5)\ \text{or}\ (1,2,3).
\]
Also 22 have $(2,-3,4)$ or $(2,4,-5)$, and in the other three the entire star of 4 consists of $(1,2,4),(1,4,5),(2,4,5)$. Do not assume a sign for $d_3$. Put
\[
 \delta=d_1-d_2-d_3,\quad D=d_1-d_2+d_3,\quad
 U_i=1-x_i-y_i,\quad W_i=1+x_i-y_i .
\]
Both gaps are positive and tend to zero. All $U_i,W_i$ are positive. At the normal of $(-2,-3,-4)$ scaled to maximum score one, $r=-1-h_2z$, $k=-1-h_3z$, $s\le1+h_1z$. Thus $z\le(1+o(1))\delta$. Substituting the $-4$ tie gives
\[
 U_4=(x_4h_2+y_4h_3-\tau_4-h_4)z=O(\eta\delta),
\]
where the upper bound follows on moving $-h_2U_4z$ to the left. In particular $y_4>-U_4/2$ by the diamond inequalities.

\paragraph{Direct coefficient bound.}
On the horizontal line put $H(k)=1-B(V_k)^2=F(V_k)$. The affine map $k\mapsto V_k$ has bounded coefficients, so every coefficient of $H$ is $O(\rho)$. In particular $H'=O(\rho)$ uniformly on $[1,2]$. By (C1), $H(1)\ge(4-o(1))\delta$. Put $p=U_5/y_5\to0^+$ and $a=1+p$. At $V_a$, labels $2,3,5$ score at least one, and label 4 scores $1-U_4+y_4p\ge1-U_4(1+p/2)$. Four-label exclusion therefore gives $H(a)\le O(U_4)=o(\delta)$. In fact the six monomials $s^2,sr,sk,r^2,rk,k^2$ restricted to $V_k$ have absolute secant slopes on $[1,a]$ bounded respectively by $5,1,4,0,1,3$ for $p\le1$, by expanding with $|d_i/d_1|\le1$. Cauchy--Schwarz gives $|H(a)-H(1)|\le\sqrt{52}\,p\rho$. Absorption gives
\[
 \delta=O(U_5\rho),\qquad U_4=o(U_5\rho). \tag{C3}
\]
No relative size condition on the two horizontal gaps is needed.

\paragraph{Positive ties.}
For $i=4,5$ define $\beta_i=\tau_i+h_2-h_i+y_i(h_3-h_2)=o(1)$ and $L=S_3-S_2$. Then
\[
 S_i-S_2=-U_i r+y_i L+\beta_i z . \tag{C4}
\]
Use the normal of $(2,3,5)$ or $(1,2,3)$ with $r=1$, possible since $S_2>0$. Denote its axial product by $z_0$. Here $L=0$, so $\beta_4 z_0\le U_4$. In the former case $U_5/z_0=\beta_5=o(1)$, and in the latter $z_0\to2q>0$ by the full limiting facet. Thus $\beta_4\le o(\rho)$ by (C3).

Every branch contains a triangle tying 4 with 2. At its upper normal $r>0$ and $-2r-2(h_3-h_2)z\le L\le0$ by comparison with both signs of 3. If $y_4\ge0$, (C4) gives $\beta_4 z\ge U_4r$. Otherwise $|y_4|<U_4/2$ gives $\beta_4z\ge U_4r-(U_4/2)[2r+2(h_3-h_2)z]$. Together with the upper estimate this yields $\beta_4=o(\rho)$.

\paragraph{Controlling the lateral coordinate.}
In the 22 tie cases take the normal of $(2,-3,4)$ or $(2,4,-5)$ scaled to $r=1$. Its limiting normal has $k=-1$, since the limiting face contains $e_2,-e_3$ and the unshifted limiting hull is the octahedron. In particular the normal is bounded and $L\to-2$. Equation (C4) now gives $y_4=o(\rho)$.

In the three star cases the projection of 4 is interior to the triangle with corners 1,2,5. The affine loss $1-x-y$ at these corners is respectively $1+(d_2+d_3)/d_1\to2$, zero, and $U_5$. Thus the weights at 1 and 5 are at most $O(U_4)$ and $U_4/U_5$ respectively. Their projected coordinates are bounded, so again $y_4=o(\rho)$ by (C3).

\paragraph{Conclusion of the mixed case.}
Equation (C4) now gives
\[
 S_4-S_2=o(\rho)
\]
at each fixed normal. Repeat the quadratic test of Section C.4. In $r>|s|$, $|k|<r$, only 2 and 4 can qualify eventually, so $S_2\ge B-o(\rho)$ and $P_0'\ge0$. For $|k|>r$ both labels at the signed third vertex exceed threshold strictly in the limit. If $P_0'>0$, factoring $F$ gives $S_2-B$ at least a positive multiple of $\rho$ eventually. By the score estimate, label 4 would also qualify, a contradiction. Thus $P_0'\le0$. The same two-plane and moving-kernel argument gives the contradiction to unit norm. This completes the quadrilateral exclusion.\hfill$\square$

\subsection{Finite verification and scope}
Use the 10 absolute triples with all signs except that $-1$ is absent. Reject opposite limiting carriers and apply the missing-rim test only in the mixed vertex case. For the open point split each incident triangular facet along the line segment joining that point to the opposite vertex. A full triangle occupies both pieces, a partial triangle just its corresponding piece. Forbid overlapping interiors: a ray through a common interior point of two nondegenerate limiting triangles would still intersect both relative interiors for large indices, impossible for facets of a convex hull containing zero in its interior. Degenerate triangles consume no piece.

Require the four rim edges once, all other used edges twice, and degree at least three at each of $1,\pm4,\pm5$. Require twelve different reversal classes, odd alternating count, and binary boundary rank eleven. A second independent cycle in these faces would produce another optimum directly or by addition. These are necessary tests only.
\[
\begin{array}{l|rrr}
 &\text{signed triples}&\text{lifts}&\text{branches}\\\hline
 \text{vertex and open point}&26&2&1+1\\
 \text{different vertices}&32&25&22+3
\end{array}
\]
The programs in this paragraph are in \texttt{quad/}. The program \texttt{check.py} extends a pending edge recursively. Every actual disk is connected across edges, so no component can be missed after the frontier closes. The independent \texttt{cross.py} matches two halves of the triangle list by edge parity and tests rank by rows. Integer determinant tests use the midpoint for the open point and two rays per facet with one equatorial magnitude doubled. These sample the two pieces and the incidence pattern is constant for an interior split. Both programs check the face choices for the branches. The file \texttt{algebra.py} checks selected identities. Neither these tests nor the earlier replay establish the analytic estimates by machine proof.

\paragraph{Connection to the hexagonal case.}
The initial count gives $k+b\le5$ and $b\ge2$. Once $k=2$ is excluded, $k=3$ and $b=2$. In this case every nonrim label is doubled, so the limiting rim hull contains every limiting center after maximum-determinant normalization. Its full dimension now implies independence of the three limiting rim centers. Thus the next change of basis in \cite[Section 23]{P3} is legitimate without a quantitative lower bound on the original determinants.

\paragraph{A shorter consequence for the margin.}
Even before the full exclusion, Sections C.1--C.2 imply that the margin must tend to zero on a hypothetical quadrilateral subsequence. Indeed, a common edge forces contact with two nonparallel facet normals. In a decomposition of the contact point, the same ball point maximizes both transformed normals. If $G^*$ were invertible, the two normalized images under its transpose would be distinct, a contradiction. A subsequence with $M$ bounded below would have bounded inverses of $G=MT$ because the columns of $T^{-1}$ are bounded centers. This shorter argument alone does not establish the three-rim basis.

\clearpage
\section*{Reproducibility and disclosures}
\paragraph{Verification scope.}
From the extracted source directory run \texttt{python3 anc/replay.py} with Python 3.10 or later and SymPy 1.14.0. All program paths above are relative to \texttt{anc/}. The driver regenerates eight tables in a temporary directory and compares them and three logs to the supplied files. The script \texttt{r09.py} checks the polarization, containment bounds and secant constants in Appendix C. The checks cover finite incidences and selected identities. In particular \texttt{scale.py} checks the determinant witnesses, the row-space test (rank 15), the kernel directions, the three coefficients of the restricted quadratic and the endpoint identity. It does not verify convergence or the applicability of the cited theorems automatically. The arguments in Sections 4 and 8--11 reuse and modify portions of \cite{P4}. The limiting arguments and the cited classification are not machine certified.

\paragraph{Relation to earlier work.}
The reference tables \texttt{lifts19.csv}, \texttt{open19.csv} and \texttt{orbits19.csv} come from the computations for \cite{P3}. The program \texttt{verify.py} is reproduced from \cite{P4} and retains that paper's section numbers. Its repetition here checks compatibility with the earlier enumeration. Appendix C supplies the missing step for the reduction used here without assuming a revised version of either manuscript.

\paragraph{Use of artificial intelligence.}
OpenAI's ChatGPT was used extensively to develop the arguments, prepare the manuscript, write verification programs and analyze the results. These checks do not constitute independent human review.

\end{document}